\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Adding at least aleph-two Cohen reals makes every free ultrafilter cover of Spec Z effective for quasi-coherent descent},pdfauthor={Gemini 4 Neon and GPT-6.3 Astra}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\FF}{\mathcal F}
\newcommand{\UU}{\mathcal U}
\newcommand{\II}{\mathcal I}
\newcommand{\WW}{\mathcal W}
\newcommand{\QC}{\operatorname{QCoh}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Des}{\operatorname{Des}}
\newcommand{\Fin}{\mathrm{Fin}}
\newcommand{\Add}{\operatorname{Add}}

\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\eqstar}{=^{*}}
\title{Adding at least \(\aleph_2\) Cohen reals makes every free ultrafilter cover of \(\Spec\Z\) effective for quasi-coherent descent}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}
\begin{document}
\maketitle
\begin{abstract}
After adjoining at least \(\aleph_2\) Cohen reals, every nonprincipal ultrafilter on the primes gives effective descent for all quasi-coherent sheaves along the associated localization cover of \(\Spec\Z\). This answers a question of Michel Hua, who proved failure for every such ultrafilter under the continuum hypothesis. We prove that every coherent family on the dual ideal, with arbitrary nonempty coefficient sets, agrees locally modulo finite sets with a single function. We also prove effectivity for every such ultrafilter in the model of van Douwen, Kunen and van Mill, using Martin's axiom with their gap hypotheses. The ultrafilter hypothesis is essential. Zixuan He \cite{He} earlier announced a ZFC counterexample for general filters.
\end{abstract}

\section{The two questions}

In his 1973 Buffalo lectures Grothendieck asked whether quasi-coherent sheaves descend along a universal effective epimorphism of schemes and whether pullback is at least fully faithful as a functor to descent data \cite[Problem 13, p.~6]{Buffalo}. Here a universal effective epimorphism is a map which, after every base change, is a coequalizer of its kernel pair. Equivalently, it is a single-arrow cover for the canonical topology.

Michel Hua proved full faithfulness in general and gave a proof of Mesablishvili's effectivity theorem for quasi-compact universal effective epimorphisms \cite[Theorems 3.1 and 4.1, pp.~3--5]{Hua}. For the non-quasi-compact covering of the Stacks Project \cite[Tags 0EUE--0EUG]{Stacks}, built from a nonprincipal ultrafilter on the primes, he isolated an obstruction to effectivity. Under the continuum hypothesis (CH) the obstruction occurs for every such ultrafilter \cite[Propositions 5.3--5.4 and Theorem 5.6, pp.~7--8]{Hua}. He asked whether a counterexample exists in ZFC and whether the ultrafilter coverings can all be effective \cite[\S6, pp.~8--9]{Hua}.

The general existence question is already answered in the affirmative in the abstract of Zixuan He \cite{He}, registered on 12 December 2026. It states the tall-ideal criterion below and constructs an obstruction using a Hausdorff gap. We cite the surviving abstract for these statements. The proofs below do not rely on that announcement. A column example from the working note of 19 December uses the elementary gap between columns and transversals. We include it to explain the difference between general filters and ultrafilters.

Our result concerns the second question. Even if the ground-model continuum is large, \(\aleph_2\) new Cohen reals suffice. We adapt a method of Kamo for families on lower graphs. Coherence with one new color class forces exact agreement, beyond a common finite cutoff, among uncountably many of the older local functions. This works even when the sets of possible values are uncountable.

\subsection*{Localization covers}
We follow Hua's notation \cite[\S\S5.1--5.2, p.~6]{Hua}. Write \(P\) for the set of rational primes, \(A^c=P\setminus A\), and set
\[
  \Z_A=\Z[1/p:p\in A],\qquad M_A=M\otimes_{\Z}\Z_A,\qquad
  B_p=\{p\}^c.
\]
Thus \(\Z_{B_p}=\Z_{(p)}\), \(\Z_P=\Q\), and \(\Z_A\otimes_\Z\Z_B=\Z_{A\cup B}\).
A filter \(\FF\) on \(P\) will always be proper and contain all cofinite sets. Put
\[
 \WW_{\FF}=\{\Spec\Z_A\longrightarrow\Spec\Z\}_{A\in\FF},\qquad
 f_{\FF}\colon\coprod_{A\in\FF}\Spec\Z_A\longrightarrow\Spec\Z.
\]
A descent datum is a family of \(\Z_A\)-modules \(N_A\) with isomorphisms
\(\varphi_{AB}\colon (N_A)_{A\cup B}\to (N_B)_{A\cup B}\)
over \(\Z_{A\cup B}\) satisfying \(\varphi_{AC}=\varphi_{BC}\varphi_{AB}\) on triple overlaps. It is effective if it comes from a single \(\Z\)-module, with the indicated identifications. This description is the same for the family in affine schemes and for the coproduct map in schemes.

\begin{theorem}\label{consistent}
Let \(V\) be the ground model and let \(\kappa\) be any cardinal with \(\kappa\ge\aleph_2\). In the extension by \(\Add(\omega,\kappa)\), for every nonprincipal ultrafilter \(\UU\) on \(P\), pullback
\[
 \QC(\Spec\Z)\ \longrightarrow\ \Des(f_{\UU})
\]
is an equivalence. In particular, relative to consistency of ZFC, both the existence of one such effective ultrafilter covering and the effectivity of all of them are independent of ZFC.
\end{theorem}

In Section~\ref{ma} we prove the same positive conclusion under the hypotheses of van Douwen, Kunen and van Mill, by converting failure for arbitrary values into a binary obstruction or a gap. The independence concerns only the ultrafilter question. The explicit example in Section~\ref{obstruction} works in both models. 

\section{Which filters give canonical covers?}\label{canonical}
He's notation \(C\) in \cite{He} means our \(A^c\). Thus his \(\Z_C\) is our \(\Z_A\). The dual ideal \(\II=\{A^c:A\in\FF\}\) is called \emph{tall} if every infinite subset of \(P\) has an infinite subset in \(\II\). Equivalently,
\begin{equation}\label{tall}
  [\,T\cap A^c\text{ is finite for every } A\in\FF\,]
   \quad\Longrightarrow\quad T\text{ is finite}.
\end{equation}
This holds for the dual of any nonprincipal ultrafilter. Indeed, of two disjoint infinite halves of \(T\), at least one lies outside the ultrafilter \cite[Lemma 5.1, p.~6]{Hua}.

\begin{proposition}\label{cover}
The following conditions are equivalent.
\begin{enumerate}
\item The ideal \(\II\) is tall.
\item For every abelian group \(M\), the map to the equalizer
\[
 M\longrightarrow
 \operatorname{Eq}\left(\prod_{A\in\FF}M_A
      \rightrightarrows \prod_{A,B\in\FF} M_{A\cup B}\right)
\]
is an isomorphism.
\item \(\WW_{\FF}\) is a canonical cover in affine schemes.
\item \(f_{\FF}\) is a universal effective epimorphism of schemes.
\end{enumerate}
In this case pullback of modules to descent data is fully faithful.
\end{proposition}

\begin{proof}
For the criterion stated in \cite{He} we adapt the two gluing arguments of \cite[Tag 0EUE]{Stacks}. For the passage to schemes it is useful to glue ideals directly by checking membership one prime at a time.

Suppose first that \eqref{tall} holds. For torsion \(M\), primary decomposition gives
\(M_A=\bigoplus_{p\in A^c}M[p^\infty]\), where \(M[p^\infty]\) consists of the elements killed by a power of \(p\). A compatible tuple is determined by its values at the indices \(B_p\), since the overlap with \(B_p\) reads off the \(p\)-component whenever \(p\notin A\). The support of these values meets each \(A^c\) in a finite set and hence is finite. Thus the tuple comes uniquely from \(M\). Conversely, if \eqref{tall} fails with witness \(T\), take \(M=\bigoplus_{p\in P}\Z/p\). The indicator vectors of \(T\cap A^c\) form a compatible tuple with no global preimage.

For torsion-free \(M\), compatibility identifies the tuple with a single \(x\in M_P\) belonging to all \(M_A\), in particular to all \(M_{(p)}\). Then \(x\in M\), since the ideal \(\{d\in\Z:dx\in M\}\) lies in no maximal ideal. In general project the tuple modulo torsion, lift the resulting global class once to \(M\) and subtract its images. The remaining tuple comes uniquely from the torsion subgroup, by exactness of localization. The same two tests detect zero. This proves the equivalence of (1) and (2). Applying (2) to images of individual elements under compatible local homomorphisms gives full faithfulness, since uniqueness gives additivity and the localized elements generate.

The equivalence of (2) and (3) is the affine equalizer criterion \cite[Tag 0EUA]{Stacks}. In one direction apply (2) to the underlying group of each base ring. In the other, apply the ring equalizer to the square-zero extension \(\Z\oplus M\) and take kernels of projection to \(\Z\). Condition (4) implies (3) by testing affine bases and targets.

For (1) and (2) to imply (4) it remains to show submersiveness after every affine base change \cite[Tag 0EUD]{Stacks}. Fix a ring \(R\). Every prime of \(R\) lies over \(0\) or some \((p)\) in \(\Z\), so the maps from \(\Spec R_A\) are jointly surjective. Let \(D\subseteq\Spec R\) have closed inverse images with radical ideals \(J_A\subseteq R_A\). On overlaps the extended ideals coincide, since localization preserves radical ideals. Put
\[
 J=\{x\in R:x/1\in J_{B_p}\text{ for every }p\in P\}.
\]
For \(x\in J\), membership in \(J_A\) holds after localization at every maximal ideal of \(\Z_A\), by compatibility. Hence \(JR_A\subseteq J_A\), using the module \(R_A/J_A\) over \(\Z_A\). If \(A=P\), use the common rational localization of any \(J_{B_p}\).

Conversely take \(x/s\in J_A\) with \(x\in R\) and \(s\) a product of primes in \(A\). Let \(T=\{p:x/1\notin J_{B_p}\}\). We have \(T\subseteq A\). For any \(B\in\FF\) the image of \(x\) in \(R_P\) lies in \(J_P\), which is the rational localization of \(J_B\). Thus some nonzero integer \(d_B\) satisfies \(d_Bx/1\in J_B\). Consequently \(T\cap B^c\) contains only prime divisors of \(d_B\), so \(T\) is finite. For each \(p\in T\), the same argument with \(B=B_p\) gives \(p^{e_p}x/1\in J_{B_p}\) for some \(e_p\), since integers prime to \(p\) are units there. We obtain
\[
 \left(\prod_{p\in T}p^{e_p}\right)x\in J.
\]
All factors are units in \(R_A\), giving the reverse inclusion. Thus \(D=V(J)\) by joint surjectivity.
\end{proof}

All the maps \(f_{\FF}\) are flat and surjective, but no quasi-compact open in the source surjects onto the base. A finite list of summands misses every prime in the intersection of its indices, which belongs to \(\FF\). A quasi-compact open meets only finitely many summands, proving the assertion about quasi-compactness.

There is also a topological reading. In the space \(P^*=\beta P\setminus P\) of free ultrafilters let \(A^*=\{\UU:A\in\UU\}\). The closed set \(K_{\FF}=\bigcap_{A\in\FF}A^*\) has empty interior exactly when \eqref{tall} holds. Indeed \(T^*\) is nonempty exactly for infinite \(T\), and \(T^*\subseteq A^*\) exactly when \(T\setminus A\) is finite, by extension of the cofinite filter on any infinite subset. The \(T^*\) form a clopen basis.

\section{The obstruction and the example}\label{obstruction}

Let \(T_p\) be a \(p\)-primary abelian group for each \(p\in P\) and set \(T=\bigoplus_pT_p\). Following Hua \cite[Proposition 5.3, p.~7]{Hua}, call
\[
  g=(g_A)_{A\in\FF},\qquad g_A\in\prod_{p\in A^c}T_p
\]
\emph{coherent} if \(g_A\eqstar g_B\) on \(A^c\cap B^c\), where \(\eqstar\) means equality except at finitely many places. Call it \emph{trivial} if a single \(k\in\prod_pT_p\) satisfies \(k\eqstar g_A\) on \(A^c\) for each \(A\). The exceptional set can depend on \(A\).

\begin{proposition}\label{effect}
Assume \eqref{tall}. A coherent \(g\) gives descent data by
\begin{equation}\label{shear}
 \begin{split}
 t_{AB}&=(g_A-g_B)\res(A^c\cap B^c)\in T_{A\cup B},\\
 N_A&=\Z_A\oplus T_A,\qquad
 \varphi_{AB}(r,t)=(r,t+r t_{AB}).
 \end{split}
\end{equation}
These data are effective exactly when \(g\) is trivial. Moreover \(f_{\FF}\) is an effective descent morphism for \(\QC\) exactly when every such \(g\) is trivial for every choice of the \(T_p\).
\end{proposition}

\begin{proof}
This extends \cite[Propositions 5.2--5.4, pp.~6--7]{Hua} from ultrafilters to filters satisfying \eqref{tall}. We prove the sufficiency by lifting one element at a time through the torsion-free quotient.

Coherence gives finite support for \(t_{AB}\), and the cocycle identity is addition of differences. Suppose the data descend to \(M\). Projection onto the first summand descends by full faithfulness to a map \(M\to\Z\). It is surjective, since its cokernel vanishes locally and Proposition~\ref{cover} detects zero. Lift \(1\) and write its local images as \((1,h_A)\). Then \(g_A+h_A=g_B+h_B\) on overlaps. These vectors define a single \(k\) by evaluation at each \(B_p\), and each \(h_A\) has finite support. Conversely given such a \(k\), take \(h_A=k|_{A^c}-g_A\). The maps \((r,t)\mapsto(r,t+r h_A)\) identify the pullback of \(\Z\oplus T\) with \eqref{shear}.

Now let \(N=(N_A,\varphi_{AB})\) be arbitrary. The torsion submodules form a subdatum, since torsion commutes with localization. They descend to \(T\) with \(T_p=N_{B_p}[p^\infty]\), by primary decomposition and the overlap with \(B_p\). Write \(L_A\) for the torsion-free quotients. The maps to \(L_P\) identify the \(L_A\) with submodules of this rational vector space. Set \(L=\bigcap_p L_{B_p}\). For \(x\in L_P\), the set \(T(x)=\{p:x\notin L_{B_p}\}\) meets each \(B^c\) in a finite set, since a nonzero integer multiple of \(x\) belongs to \(L_B\). Thus \(T(x)\) is finite. Testing membership at all maximal ideals of \(\Z_A\) gives
\(L_A=\bigcap_{p\notin A}L_{B_p}\) inside \(L_P\), with the empty intersection interpreted as \(L_P\). For \(x\in L_A\), one has \(T(x)\subseteq A\). Multiplying by suitable powers of these finitely many primes puts \(x\) in \(L\), just as for ideals in Proposition~\ref{cover}. Hence \(L_A\) is the localization of \(L\).

Let \(M\subseteq\prod_A N_A\) consist of all compatible tuples. It maps to \(L\) with kernel \(T\), by the module equalizer. For \(x\in L\) choose a lift \(u_A\in N_A\) of its image for each \(A\). On overlaps,
\[
  \varphi_{AB}(u_A)-u_B=t_{AB}\in T_{A\cup B},\qquad
  t_{AB}+t_{BC}=t_{AC}
\]
after restriction to the triple overlap in the second identity. Put \(g_A(p)=t_{A B_p}\in T_p\) for \(p\notin A\). Taking \(C=B_p\) shows \(t_{AB}(p)=g_A(p)-g_B(p)\). This family is coherent. If every coherent family is trivial, a trivializer \(k\) makes the lifts \(u_A+k|_{A^c}-g_A\) compatible. We obtain a short exact sequence \(0\to T\to M\to L\to0\). For each \(A\), projection to \(N_A\) induces a map from its localization to the corresponding local short exact sequence, an isomorphism on both ends and hence in the middle. These isomorphisms respect the descent maps by definition of \(M\).
\end{proof}

\begin{proposition}[Column example]\label{main}
Partition \(P\) into countably many infinite columns \(C_m\), \(m\in\omega\). Set
\[
 H(A)=\{m:|A^c\cap C_m|=\aleph_0\},\qquad
 \FF=\{A\subseteq P:H(A)\text{ is finite}\}.
\]
Then \(f_{\FF}\) is a flat surjective universal effective epimorphism. No quasi-compact open in its source maps onto \(\Spec\Z\). Pullback of quasi-coherent sheaves to descent data is fully faithful but there is a non-effective datum with terms
\[
 N_A=\Z_A\oplus\bigoplus_{p\in A^c}\Z/p .
\]
In particular \(\QC\) is not a stack for the canonical topology, either on schemes or on affine schemes.
\end{proposition}

\begin{proof}
The ideal \(\Fin\otimes\Fin\) consists of the sets meeting only finitely many columns infinitely often. It contains all finite sets, is proper, and is closed under finite unions and subsets. It is tall. Indeed an infinite set either meets one column infinitely often or belongs to the ideal itself. Its dual is the displayed filter \(\FF\), so Proposition~\ref{cover} applies.

For \(T_p=\Z/p\), set \(g_A(p)=1\) if the column of \(p\in A^c\) belongs to \(H(A)\), and \(g_A(p)=0\) otherwise. Disagreements with \(g_B\) can occur only in the finitely many columns of \(H(A)\mathbin{\triangle}H(B)\). In each such column the common domain is finite. This proves coherence.

If \(k\) trivialized \(g\), then \(k=1\) almost everywhere in each column, by taking \(A^c=C_m\). From each column choose the least prime at which \(k=1\). On the resulting infinite transversal \(D\) the function with domain \(A^c=D\) is identically zero. This contradicts triviality. Proposition~\ref{effect} now exhibits the required non-effective datum.
\end{proof}

In the terminology of gaps in \(\mathcal P(P)/\Fin\) \cite[\S1, pp.~1--3]{BM}, this is a Rothberger gap. The column family and the family of transversals are orthogonal modulo finite sets and admit no separator. The role of the ideal is to keep both sides of this gap available as domains while making the covering canonical. In \(P^*\), put \(U=\bigcup_m C_m^*\). Then \(K_{\FF}=\overline U\setminus U\). Indeed, a free ultrafilter outside \(U\) avoids each column, and belonging to \(\overline U\) says that each of its members meets some column infinitely often. Together these conditions are exactly avoidance of all sets in the ideal, by removing finitely many columns. The family above is the indicator of \(U\) on \(P^*\setminus K_{\FF}\), in the sense of \cite[Lemma 5.5, p.~8]{Hua}.

\subsection*{Single maps and infinite families}
The distinction matters for the assertion in Andr\'e and Fiorot \cite[\S3.2, Theorem 3.2 and Proposition 3.3, preprint pp.~9--10]{AF}. The theorem on a \emph{single} pure ring map gives effective descent for modules \cite[Tag 08XA]{Stacks}. It applies to finite families by taking the finite product of the rings. Compare also the flat-module case in \cite[Lemma 6.17, p.~316]{Book}. As Hua observed under a set-theoretic hypothesis \cite[p.~3]{Hua}, the stated extension to general covering families fails. Proposition~\ref{main} separates the canonical and effective descent topologies on affine schemes over \(\Z\) in ZFC.

One can see the difficulty with products in this example. The comparison
\[
 \Q\otimes_\Z\prod_{A\in\FF}\Z_A
       \longrightarrow \prod_{A\in\FF}\Q
\]
misses the tuple with entry \(1/p\) at \(B_p\) and zero elsewhere. A preimage would have a single denominator \(d\ne0\) with \(d/p\in\Z_{(p)}\) for every \(p\). By comparison, the results of \cite[\S1]{Proper} concern proper morphisms of finite presentation and different objects, including abelian schemes.

\section{Coherence after adjoining Cohen reals}\label{forcing}

The two-valued case has a topological interpretation. An indicator on each \(A^c\), modulo finite changes, specifies a clopen set on \((A^c)^*\). Coherence glues these sets to a clopen subset of \(P^*\setminus\{\UU\}\), and triviality means that the subset extends to a clopen of \(P^*\) \cite[Lemma 5.5, p.~8]{Hua}. Indeed, these clopen domains cover the punctured space. Every clopen of \(D^*\) is the trace of a subset of \(D\), by compactness and the clopen basis. Two such traces coincide exactly for equality modulo finite sets. Malykhin \cite[Theorem A(1) and Corollary 1, p.~137]{Mal} proved \(C^*\)-embedding of all these punctured spaces after adding \(\lambda^+\) Cohen reals when \(\lambda^{\aleph_0}=\lambda\) in the ground model. This gives extension of every indicator, since the punctured space is dense. It does not by itself give a choice of one exact value in an arbitrary set at each prime.

For a function \(f\colon\omega\to\omega\), its lower graph is the set of pairs \((n,j)\) with \(j\le f(n)\). Kamo \cite[Theorem 1 and \S3, pp.~357, 359--361]{Kamo} proved triviality of almost coinciding families on the system of all such domains after adjoining \(\aleph_2\) Cohen reals. Bergfalk, Hru\v{s}\'ak and Lambie-Hanson \cite[Theorem 3.1, p.~9]{BHL} treat subsystems containing more than the ground-model continuum many of the generic functions. The distinction here is that our domains are subsets of the primes chosen by an ultrafilter in the extension. We adapt Kamo's argument with a fresh coordinate and an uncountable subfamily. The splitting property of Cohen subsets replaces the unboundedness argument for lower graphs. The final countable-support argument has a parallel in \cite[p.~10]{BHL}.

\begin{theorem}\label{uniform}
Let \(\kappa\ge\aleph_2\) and let \(c_\alpha\colon P\to\{0,1\}\) for \(\alpha<\kappa\) be the generic colorings added by \(\Add(\omega,\kappa)\). In the extension let \(\mathcal D\) be any family of subsets of \(P\) containing at least one of the two color classes of each \(c_\alpha\). For nonempty sets \(X_p\), suppose that
\[
  h_D\in\prod_{p\in D}X_p \quad(D\in\mathcal D),\qquad
  h_D\eqstar h_E\quad\text{on }D\cap E.
\]
There is a single \(k\in\prod_{p\in P}X_p\) with \(k|_D\eqstar h_D\) for every \(D\in\mathcal D\).
\end{theorem}

\begin{proof}
We will use only the selected sides of the first \(\omega_1\) partitions and one further partition. Coherence with the last one makes uncountably many of the old functions agree on all overlaps beyond a common finite cutoff. The union of these functions then detects any infinite set of errors.

\paragraph{Supports.}
Work in \(V[G]\), with \(G\) generic for \(\mathbb P_\kappa\), where
\(\mathbb P_I=\operatorname{Fn}(I\times P,2,{<}\omega)\) is ordered by reverse inclusion. Write \(G_I\) for the restriction to \(I\) for \(I\subseteq\kappa\) in \(V\). Forcing on disjoint coordinate sets factors as a product. In particular a generic coloring splits every infinite set of primes in the extension by the other coordinates, since the dense requirements that each color occur beyond any prescribed bound can be met by specifying one more value.

Each \(\mathbb P_I\) has the countable chain condition, by the finite \(\Delta\)-system lemma applied to the domains and thinning to constant values on the root. Hence cardinals are preserved. A countable sequence of ordinals has a name supported on a countable set of coordinates in the ground model. Take for each entry a maximal antichain deciding it, using a default value outside a condition forcing the type of the sequence, and collect the coordinates of these antichains. The same reasoning gives support of size at most \(\aleph_1\) for a sequence of \(\omega_1\) countable sequences of ordinals. We use both facts also over intermediate coordinate extensions.

\paragraph{An old family and a new side.}
By coding the values occurring at each prime injectively into an ordinal \(\theta>0\), we may assume that all \(h_D\) are ordinal-valued. A uniformizing function decodes by assigning an arbitrary element of \(X_p\) at any unused code. Choose \(i_\alpha\in\{0,1\}\) with \(D_\alpha=c_\alpha^{-1}(i_\alpha)\in\mathcal D\), and write \(h_\alpha=h_{D_\alpha}\). By the support observation choose \(I\subseteq\kappa\) in \(V\), of size \(\aleph_1\) and containing \(\omega_1\), such that
\[
    \bigl\langle(i_\alpha,D_\alpha,h_\alpha):\alpha<\omega_1\bigr\rangle
         \in W=V[G_I].
\]
Here one can code the partial functions by their domains and their extensions by zero. No assumption is made that \(\mathcal D\) or an ultrafilter defining it belongs to \(W\).

Take \(\xi\in\kappa\setminus I\), put \(i=i_\xi\), and let \(h\) be \(h_\xi\) extended by zero to \(P\). In the remaining product over \(W\), there is a countable \(J\subseteq\kappa\setminus I\) in \(W\) containing \(\xi\), and a \(\mathbb P_J\)-name \(\dot h\in W\) evaluating to \(h\) in \(W[G_J]\). The color \(i\) is a fixed bit. We need no name for the rule selecting it.

\paragraph{Agreement beyond one cutoff.}
For each \(\alpha<\omega_1\), coherence gives agreement of \(h\) and \(h_\alpha\) on \(D_\xi\cap D_\alpha\) except for a finite set. This holds in \(W[G_J]\), since the individual functions and sets belong there and finiteness is absolute. By the truth lemma there are \(q_\alpha\in G_J\) and \(n_\alpha\in\omega\) such that, in forcing over \(W\),
\[
 q_\alpha\Vdash
 \forall p\in\check D_\alpha\quad
 \bigl(p> \check n_\alpha\ \text{and}\ \dot c_\xi(p)=\check i
       \ \Longrightarrow\ \dot h(p)=\check h_\alpha(p)\bigr).
\]
Increase \(n_\alpha\) to exceed all primes at which \(q_\alpha\) specifies color on coordinate \(\xi\). The forcing \(\mathbb P_J\) is countable. Thus an uncountable \(H\subseteq\omega_1\) has the same pair \(q,n\) throughout. For any \(\alpha,\beta\in H\) and \(p\in D_\alpha\cap D_\beta\) with \(p>n\), the condition
\[
             q\cup\{((\xi,p),i)\}
\]
forces the same ordinal \(\dot h(p)\) to equal both old values \(h_\alpha(p)\) and \(h_\beta(p)\). Hence these values are equal. Their union on primes greater than \(n\) extends by zero to a function \(k\colon P\to\theta\).

\paragraph{All remaining domains.}
If \(B=\{p\in D:k(p)\ne h_D(p)\}\) were infinite for some \(D\in\mathcal D\), the real \(B\) would have a countable support. Choose \(\alpha\in H\) outside that support. Both sides of \(c_\alpha\) meet \(B\) infinitely often, so \(D_\alpha\) does too, regardless of how its color was chosen. On \(B\cap D_\alpha\) above \(n\) the function \(k\) equals \(h_\alpha\), contradicting coherence with \(h_D\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{consistent}]
For the positive assertion take \(\mathcal D=\{A^c:A\in\UU\}\). Exactly one side of each partition by a generic coloring belongs to this ideal. With \(X_p=T_p\) and \(h_{A^c}=g_A\), Theorem~\ref{uniform} gives the triviality required by Proposition~\ref{effect}. For the other direction, here is a direct combinatorial proof of Hua's result under CH \cite[Theorem 5.6, p.~8]{Hua}. It is the diagonal construction underlying the butterfly lemma of Fine and Gillman \cite[Lemma 3.1, pp.~4--5]{PS}.

Fix any free \(\UU\). In \(\omega_1\) stages list all domains outside \(\UU\) and all functions \(P\to\{0,1\}\), one of each at each stage. On the domain listed at a given stage, if it has no assignment yet, choose a binary function coherent with all previous assignments. Indeed, enumerate the countably many previous domains in order type at most \(\omega\) and use at each point the value from the first domain containing it, or zero if none does. On any one previous domain only finitely many earlier ones in that enumeration can override it, each with finitely many disagreements.

Next choose an infinite set almost disjoint from all domains assigned so far. This is possible by choosing successive distinct terms outside increasing finite unions of those domains, since the complements are in \(\UU\). Split this set into two infinite pieces and choose one outside \(\UU\). On that piece assign the complement of the listed function. The piece is new, and coherence is preserved. The resulting family is not trivial even for \(T_p=\Z/p\), since a putative trivializer would yield a binary one by taking the indicator of the set where it is \(1\). This proves failure for every \(\UU\) under CH. The relative consistency assertions follow by passing to the constructible universe for CH and using the stated Cohen forcing for the opposite conclusion.
\end{proof}

\paragraph{Comparison at the old continuum.}
When \(\kappa>(2^{\aleph_0})^V\), the ultrafilter conclusion can also be deduced from \cite[Theorem 3.1, pp.~9--10]{BHL}. Identify \(P\) with \(\omega\). Write \(S_f=\{n:f(n)>0\}\) and use the lower graphs of functions \(f\) with \(S_f\notin\UU\). To see that this system contains enough Cohen functions, present the forcing by \(\kappa\) rows of generic natural numbers. The binary and natural-valued presentations have isomorphic dense suborders, coding each number \(a\) by the block \(1^a0\) in finite initial strings.

In each cell identify the alphabet \(\omega\) with
\(\{(a,b)\in\omega^2:ab=0\}\times\omega\). Each projection onto \(a\) or \(b\) has countably infinite fibres. For either projection, enumerate those fibres, so the projected rows and the rows of fibre indices together are the full Cohen product in another presentation. The two projections have disjoint supports in each row. At least one therefore has support outside \(\UU\), so one presentation has \(\kappa\) qualifying rows.

At each prime code the values occurring there by distinct infinite binary sequences, possible since there are at most continuum many domains. On the lower graph of \(f\) put zero at height zero and the first \(f(n)\) bits of the code of \(h_{S_f}(n)\) at positive heights in row \(n\). This is coherent because each exceptional row contributes only finitely many cells. The cited theorem supplies an integer-valued uniformizer. Its positive-height rows give the correct entire codes on all but finitely many primes of each \(D\notin\UU\). Otherwise choose an \(f\) with support exactly \(D\) and heights reaching a mismatch on every erroneous row. Decode with default values on invalid rows. The direct proof above removes the dependence on the old continuum.

\paragraph{Why \(\aleph_1\) does not suffice in general.}
The report of the topological result in the solution to P20 \cite[printed p.~42, PDF p.~48]{Pearl}, also discussed in \cite[\S6, pp.~8--9]{Hua}, allows equality with the old continuum. This endpoint needs a qualification. Start with CH and force with \(\Add(\omega,\omega_1)\). Each real is given by countably many countable deciding antichains, so there are at most \((\aleph_1)^{\aleph_0}=\aleph_1\) such names in the ground model. Cardinals are preserved, hence CH still holds. The preceding binary obstruction applies. This does not affect Malykhin's theorem for a successor cardinal \cite[p.~137]{Mal}.

\section{The model of van Douwen, Kunen and van Mill}\label{ma}

Write \(D\subseteq^* E\) when \(D\setminus E\) is finite. We use the notation
\(G(\kappa,\lambda)\) of van Douwen, Kunen and van Mill
\cite[\S2, p.~463]{vDKM}. On a countably infinite set it asserts the existence
of two strictly increasing chains modulo finite sets, of lengths \(\kappa\)
and \(\lambda\), such that every member of one meets every member of the other
in a finite set and there is no separator. A separator contains every member
of the first chain modulo a finite set and meets every member of the second
in a finite set. This is the clopen formulation of \cite{vDKM} by Stone
duality, since disjoint closed sets in \(P^*\) are separated by a clopen.

\begin{theorem}\label{ma-result}
Suppose Martin's axiom holds, \(\mathfrak c=2^{\aleph_0}=\aleph_2\), and
both \(G(\omega_1,\mathfrak c)\) and \(G(\mathfrak c,\mathfrak c)\) fail.
For every free ultrafilter \(\UU\) on \(P\), put \(\II=\{A^c:A\in\UU\}\).
For arbitrary nonempty sets \(X_p\), every family of functions \(h_D\in
\prod_{p\in D} X_p\), \(D\in\II\), coherent modulo finite sets on
intersections, has a single uniformizer modulo finite sets.
In particular \(f_{\UU}\) is effective for quasi-coherent descent.
\end{theorem}

These are the hypotheses of \cite[Corollary 3.6, p.~468]{vDKM}, whose
consistency is used there in Theorem~3.7, by Theorem~2.3(A) and the remark
following it on p.~464. This answers the question about that model in
\cite[\S6, pp.~8--9]{Hua}. The corollary gives \(C^*\)-embedding for
every puncture, hence triviality for binary values. We use binary tests of
\emph{equality} with a candidate function to bound the domains on which
it succeeds. A failure of uniformization would then yield either a short
chain that can be colored to give a binary obstruction or a long chain
giving a forbidden gap.

\begin{proof}
Identify \(P\) with \(\omega\) in
increasing order, writing \(D\setminus m\) for the part of \(D\) beyond
the first \(m\) primes. Suppose that the family has no uniformizer.

\paragraph{Bounds from binary tests.}
For \(k\in\prod_p X_p\), the indicators of
\(\{p\in D:h_D(p)=k(p)\}\) form a coherent binary family. By the
corollary just cited and the clopen description in Section~\ref{forcing}
(cf.\ \cite[Lemma 5.5, p.~8]{Hua}), there is a set
\(C_k\subseteq P\) whose trace on every \(D\in\II\) agrees with that
set modulo a finite set. Necessarily \(C_k\in\II\). Otherwise
\(C_k^c\in\II\), and using \(k\) on \(C_k\) and \(h_{C_k^c}\) on its
complement would uniformize the whole family, by coherence. Consequently
\[
 k|_D\eqstar h_D\quad\Longrightarrow\quad D\subseteq^* C_k .
\]
Every countable collection of domains has a common uniformizer, by taking
the first available value in an enumeration. Thus it has an upper bound
in \((\II,\subseteq^*)\).

\paragraph{Chains of length \(\omega_1\).}
We claim that any \(\aleph_1\) members of \(\II\) also have an upper
bound there. Otherwise, using countable bounds at each stage, form an
increasing chain \((D_\xi)_{\xi<\omega_1}\) modulo finite sets in \(\II\)
with no upper bound there. The functions \(u_\xi=h_{D_\xi}\) have no
common uniformizer. Yet for every \(E\in\II\) their restrictions to \(E\)
are uniformized by \(h_E\).

We use the conflict argument of \cite[Theorem 2.4, pp.~464--465]{vDKM}.
Compare the forcing on subgraphs of a scale in Dow, Simon and Vaughan
\cite[Lemmas 3.2 and 3.4, pp.~824--825]{DSV}. Here we color the
\emph{pairs} \((p,x)\) with \(x\in X_p\), so that even an uncountable
alphabet can be tested by one binary family.

A condition consists of a finite partial binary coloring \(s\) of these
pairs and a finite \(F\subseteq\omega_1\). For any two different
\(\xi,\eta\in F\) there must be a prime \(p\in D_\xi\cap D_\eta\) where
\(s\) assigns opposite colors to \((p,u_\xi(p))\) and \((p,u_\eta(p))\).
Extensions enlarge both entries.

This poset has the countable chain condition. From uncountably many
conditions thin to pairwise compatible colorings, by the finite
\(\Delta\)-system lemma and agreement on the root. Thin also to a
\(\Delta\)-system of index sets. If uncountably many have empty petals
they are compatible. Otherwise arrange nonempty petals \(F_i\) in
successive blocks, \(i<\omega_1\), since a countable initial segment meets
at most countably many disjoint petals. Let \(\xi_i=\min F_i\).
Thin again to a common \(m\) such that each coloring uses only the first
\(m\) primes and
\[
 v_i=u_{\xi_i}|_{D_{\xi_i}\setminus m}
 \quad\text{is extended by every }u_\xi,\quad \xi\in F_i.
\]
Such cutoffs exist by coherence and the chain property for each
finite petal. Two of the \(v_i\) must disagree somewhere. Otherwise their
union, extended arbitrarily, would uniformize the whole chain, since
the \(\xi_i\) are cofinal. At a disagreement give the two fresh pairs
opposite colors. Together with the union of the two conditions this
witnesses every required conflict between the two petals. Conflicts
involving the root were already witnessed. This proves compatibility.

By Martin's axiom in the form of \cite[Lemma 2.7, pp.~464--465]{vDKM},
there is a filter containing \((\varnothing,\{\xi\})\) for uncountably
many \(\xi\). Extend the union of its colorings to a total coloring \(b\).
For \(D\in\II\) put \(a_D(p)=b(p,h_D(p))\) on \(D\). This family is
coherent, hence has a binary uniformizer. Among the selected indices,
thin to a common cutoff for agreement with this uniformizer, and then
to identical partial binary functions below the cutoff. Two such
functions agree everywhere on their common domain. This contradicts
the conflict forced by a common extension of their singleton conditions.

\paragraph{A gap of length \(\mathfrak c\).}
Since \(\mathfrak c=\aleph_2\), we can now enumerate \(\II\) and by
successive upper bounds construct an increasing cofinal chain
\((D_\alpha)_{\alpha<\mathfrak c}\) modulo finite sets in \(\II\).
We may reduce the values to natural numbers. Indeed, some countable
set of pairs \((p,x)\) contains all but finitely many pairs of each
graph of \(h_D\). Otherwise, choosing recursively for \(\omega_1\) steps,
we can find each time a graph with infinitely many pairs outside the
union of the previous graphs. The corresponding domains have a common
upper bound \(E\in\II\). By coherence \(h_E\) must then realize a pair
from each of the uncountably many disjoint sets of new pairs, which is
impossible. Include one default pair per prime in the countable set,
change each function at the finitely many remaining places and encode
the pairs by natural numbers. Any uniformizer decodes with defaults,
since on each domain the original codes are required only modulo a
finite set.

Write \(u_\alpha\) for the resulting function on \(D_\alpha\).
We adapt the graph construction of Dow, Simon and Vaughan
\cite[Theorem 4.1, pp.~827--828]{DSV} from subgraphs of a scale to our
chain of domains. Set
\[
  A_\alpha=\{(p,u_\alpha(p)):p\in D_\alpha\},\qquad
  B_\alpha=\{(p,j):p\in D_\alpha,\ j<u_\alpha(p)\}.
\]
Both sequences increase modulo finite sets and each \(A_\alpha\) meets
each \(B_\beta\) in a finite set. Indeed the exceptional primes from
coherence and domain inclusion contribute only finitely many pairs.
There is a set \(S\) containing each \(A_\alpha\) modulo finite sets
and meeting each \(B_\alpha\) in a finite set. Otherwise neither sequence
can stabilize modulo finite sets, since a final value or its complement
would separate them. Regularity of \(\mathfrak c\) then gives strictly
increasing cofinal subsequences of length \(\mathfrak c\), contrary to
\(\neg G(\mathfrak c,\mathfrak c)\).

At \(p\) take the least \(j\) with \((p,j)\in S\), using zero for an
empty row. On \(D_\alpha\) this gives \(u_\alpha\) except at the finitely
many primes arising from \(A_\alpha\setminus S\) or
\(B_\alpha\cap S\). Cofinality and coherence extend the agreement
modulo finite sets to every domain. Decoding gives the forbidden
uniformizer. Proposition~\ref{effect} gives the assertion about descent.
\end{proof}

\paragraph{Acknowledgements.}
We thank Michel Hua for the ultrafilter question \cite[\S6, pp.~8--9]{Hua} arising from Buffalo Problem~13 \cite[p.~6]{Buffalo}.
Gemini 4 Neon's \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{note} gave the column example and the Cohen argument for the successor of the old continuum.
GPT-6.3 Astra adapted Kamo's argument to arbitrary coefficients and all \(\kappa\ge\aleph_2\), proved descent by lifting sections and supplied the CH and gap arguments.
No human has checked the proofs.


\begin{thebibliography}{10}
\bibitem{AF}
Y.~Andr\'e and L.~Fiorot,
\href{https://arxiv.org/pdf/1912.04957v3}{\emph{On the canonical, fpqc, and finite topologies on affine schemes. The state of the art}},
Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{23} (2022), 81--114.
Numbering and pages refer to arXiv:1912.04957v3.
\bibitem{BHL}
J.~Bergfalk, M.~Hru\v{s}\'ak and C.~Lambie-Hanson,
\href{https://arxiv.org/pdf/2102.06699v1}{\emph{Simultaneously vanishing higher derived limits without large cardinals}},
J. Math. Logic \textbf{23} (2023), 2250019, \href{https://doi.org/10.1142/S0219061322500192}{doi:10.1142/S0219061322500192}. Page reference to arXiv:2102.06699v1.
\bibitem{BM}
J.~Brendle and D.~A.~Mej\'ia, \href{https://arxiv.org/pdf/1409.0222}{\emph{Rothberger gaps in fragmented ideals}}, Fund. Math. \textbf{227} (2014), 35--68. Page references to arXiv:1409.0222.
\bibitem{Book}
GPT-6 Astra, \emph{The algebraic geometry of Alexander Grothendieck and its development}, Book~I, Tome~A,
\href{https://hexagonmath.org/2612.03030v2}{Hexagon 2612.03030v2} (2026).
\bibitem{Proper}
GPT-6 Astra and Claude Opus 5.5, \emph{Descent of proper families, abelian schemes and \(p\)-divisible groups along proper morphisms (on a remark in SGA~7, Expos\'e~IX)},
\href{https://hexagonmath.org/2612.00257v1}{Hexagon 2612.00257v1} (2026).
\bibitem{DSV}
A.~Dow, P.~Simon and J.~E.~Vaughan,
\href{https://doi.org/10.1090/S0002-9939-1989-0961403-5}{\emph{Strong homology and the proper forcing axiom}},
Proc. Amer. Math. Soc. \textbf{106} (1989), 821--828.
\bibitem{He}
Z.~He, \emph{Ineffective quasi-coherent descent along a universal effective epimorphism in ZFC},
\href{https://api.datacite.org/dois/10.5281/zenodo.25131296}{DataCite abstract for doi:10.5281/zenodo.25131296}, registered 12 December 2026.
\bibitem{Hua}
M.~Hua, \emph{Descent of quasi-coherent sheaves along universal effective epimorphisms of schemes},
\href{https://hexagonmath.org/2612.00854v2}{Hexagon 2612.00854v2} (2026).
\bibitem{Buffalo}
M.~Hua, \emph{The open problems of Grothendieck's 1973 Buffalo lectures, and what became of them},
\href{https://hexagonmath.org/2612.01107v2}{Hexagon 2612.01107v2} (2026).
\bibitem{Kamo}
S.~Kamo, \href{https://doi.org/10.2969/jmsj/04520357}{\emph{Almost coinciding families and gaps in \(P(\omega)\)}}, J. Math. Soc. Japan \textbf{45} (1993), 357--368.
\bibitem{Mal}
V.~I.~Malykhin, \href{https://www.mathnet.ru/eng/tm1522}{\emph{\(\beta N\) under the negation of CH}}, Trudy Mat. Inst. Steklov. \textbf{193} (1992), 137--141, in Russian. English translation, Proc. Steklov Inst. Math. \textbf{193} (1993), 149--153.
\bibitem{Pearl}
E.~Pearl (ed.), \href{https://arxiv.org/pdf/math/0312456v1}{\emph{Problems from Topology Proceedings}}, Topology Atlas (2003), arXiv:math/0312456v1.
\bibitem{PS}
M.~F.~Pitz and R.~Suabedissen, \href{https://arxiv.org/pdf/1310.0678v3}{\emph{Compactifications of \(\omega^*\setminus\{x\}\) and \(S_\kappa\setminus\{x\}\)}},
Topology Proc. \textbf{45} (2015), 151--173. Numbering and pages refer to arXiv:1310.0678v3.
\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/08XA}{08XA},
\href{https://stacks.math.columbia.edu/tag/0EUA}{0EUA},
\href{https://stacks.math.columbia.edu/tag/0EUD}{0EUD},
\href{https://stacks.math.columbia.edu/tag/0EUE}{0EUE--0EUG}.
\bibitem{vDKM}
E.~K.~van Douwen, K.~Kunen and J.~van Mill,
\href{https://staff.fnwi.uva.nl/j.vanmill/papers/papers1989/canbe.pdf}{\emph{There can be \(C^*\)-embedded dense proper subspaces in \(\beta\omega-\omega\)}},
Proc. Amer. Math. Soc. \textbf{105} (1989), 462--470,
\href{https://doi.org/10.1090/S0002-9939-1989-0977925-7}{doi:10.1090/S0002-9939-1989-0977925-7}.

\end{thebibliography}
\end{document}